\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\F}{\mathcal F}

\newcommand{\V}{\mathcal V}
\newcommand{\ind}{\mathbf 1}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\orb}{\operatorname{Orb}}
\newcommand{\eps}{\varepsilon}
\title[Counterexamples in perspective]{Beyond the Halo Conjecture: Counterexamples in Perspective}
\author{Fengyou Sun}
\date{December 16, 2026}
\begin{document}
\begin{abstract}
We develop a structural theory of counterexample transfer for the native differentiation problem of homothecy-invariant Busemann--Feller density bases. First, a product with an auxiliary density basis of strictly smaller restricted critical exponent preserves a doubling halo of superlinear lower power type and transfers native divergence. Second, anchored inner approximation replaces nested exhaustion: arbitrary open prototypes admit finite-ball reconstructions, and connected prototypes admit real-analytic topological-ball reconstructions in the original dimension. These approximations preserve power endpoints and can converge monotonically to the original halo. Third, from any native counterexample we extract continuum many pairwise almost-disjoint prototype families, sharing a common native failure witness; at a power endpoint the common witness has infinite upper limit of shrinking averages. Finally, an explicit deterministic layered incidence model has uniform restricted weak-type constants and unbounded full weak-type constants, with a sharp finite-scale power profile. Its realization as a fully homothecy-invariant Euclidean basis remains a separate uniform orbit-control problem. The transfer and finite-configuration theorems do not rely on the validity of any recent proposed disproof of the Halo Conjecture.
\end{abstract}
\maketitle

\section{Introduction}
The Halo Conjecture of de Guzm\'an \cite{deguzman} asks whether the indicator halo of a homothecy-invariant differentiation basis determines its native differentiation class. See \cite{hagelstein,soria,rubio,berezhnoi} for the background and the distinction between restricted and full weak estimates. A recent preprint of Goel \cite{goel} claims a disproof for every power $p>1$ on the line and in the plane, with finite unions of intervals and real-analytic Jordan domains, respectively. We neither assume that its proof has been independently validated nor claim to reproduce it. Instead, we ask what counterexamples, if available, necessarily generate and how independent finite obstructions can be constructed.

The companion article \cite{companion} develops complementary-energy criteria, native endpoint failure, cube-product lifting and analytic inner exhaustion. The present article extends those tools in three directions: mixed critical exponents, nonnested geometric reconstruction, and hereditary proliferation of native counterexamples. The last direction applies even without doubling. A fourth contribution is a deterministic finite model of critical energy accumulation. The construction has no random choice of geometries, but its restricted estimate is proved only for the specified finite family, not for its entire homothecy saturation.

The distinction between an unconditional implication and an unconditional existence statement is maintained throughout. In particular, a theorem producing new counterexamples from a seed does not by itself prove that such a seed exists. Nor is a collection of counterexamples derived from one seed a collection of independent disproofs. Our objective is to separate geometric form, analytic obstruction and orbit uniformity, so that each can be studied in its own right.

\section{Notation and preliminary facts}
A basis $\B$ is a nonempty collection of bounded nonempty open subsets of $\R^n$, invariant under translations and positive dilations, with every point of a region allowed to use it (the Busemann--Feller property). Set
\[
 M_\B f(x)=\sup_{x\in R\in\B}\frac{1}{|R|}\int_R |f|,\qquad
 C_\B(\alpha)=\sup_{0<|E|<\infty}\frac{|\{M_\B\ind_E>\alpha\}|}{|E|},
\]
where $E$ is Lebesgue measurable and $0<\alpha<1$. The truncated operator $M_{\B,\delta}$ uses only regions with $\diam R<\delta$. Write
\[
 \Phi_\B(t)=\begin{cases}t,&0\le t\le1,\\ C_\B(1/t),&t>1.\end{cases}
\]
The classical Tauberian criterion identifies density bases with finiteness of $C_\B(\alpha)$ for all $0<\alpha<1$ (see \cite{deguzman,hagelstein}). We call a density basis native-certified if it differentiates every $f$ satisfying $\int\Phi_\B(|f|)<\infty$. A native counterexample is a density basis that is not native-certified. All comparisons denoted by $\lesssim$ or $\asymp$ have constants independent of the scale or configuration in question.

The native gauge is increasing and satisfies $\Phi_\B(t)\ge t$. Indeed, an indicator occupying just more than $1/t$ of a single region activates that region. By selecting a proportion of a testing set on each atom of a finite incidence partition, one also obtains that $\Phi_\B(t)/t$ is nondecreasing. We use continuity of the halo on $(1,\infty)$ for homothecy-invariant density bases \cite{beznosova}; continuity at one is not required.

\begin{lemma}[Countable reduction]\label{lem:count}
Every basis as above has a subbasis generated by countably many homothecy orbits with identical maximal operators, strict diameter truncations and upper and lower extrema of signed averages.
\end{lemma}
\begin{proof}
For each integer $N$, rational open ball $Q$, and positive rational $d$, select a countable $L^1((-N,N)^n)$-dense collection of indicators of actual regions contained in $(-N,N)^n$, containing $Q$, and with diameter less than $d$. Take the complete orbits of all selected regions. Given $x\in R$ and $\diam R<\delta$, choose $N,Q,d$ with $x\in Q\subset R\subset(-N,N)^n$ and $\diam R<d<\delta$. Selected indicators approach $\ind_R$ in measure with the same anchor and cutoff. Absolute continuity of integration gives convergence of averages of every locally integrable function. The full and truncated extrema therefore agree. For a countably generated basis, rational translations and positive rational dilations suffice to compute the same extrema, by continuity in measure of affine copies and openness at the anchor. This also justifies joint measurability of the fiberwise maximal operators below.
\end{proof}

\begin{lemma}[Bounded testing and endpoint failure]\label{lem:failure}
Let $\Psi$ be a finite increasing gauge with $\Psi(0)=0$, $\Psi(t)\ge t$, and $\B$ a density basis. If for every $\lambda>0$ there is $K_\lambda<\infty$ such that
\begin{equation}\label{eq:mod}
 |\{M_\B h>\lambda\}|\le K_\lambda\int\Psi(h)
\end{equation}
for bounded nonnegative compactly supported $h$, then $\B$ differentiates every $f$ with $\int\Psi(|f|)<\infty$. In particular, if $\Psi=\Phi_\B$ and native certification fails, the ratios in \eqref{eq:mod} are unbounded at some fixed threshold.
\end{lemma}
\begin{proof}
Monotone amplitude and spatial truncation extends \eqref{eq:mod} to every nonnegative $h$ of finite modular, by monotone convergence of strict maximal superlevel sets. Truncate $f$ to bounded functions of bounded support; the modular of the discarded part tends to zero. Bounded compactly supported functions can be approximated in $L^1$ by continuous compactly supported functions with a common amplitude bound. For any fixed $0<\lambda<T$, the density basis gives
\[
 |\{M_\B h>\lambda\}|\le T^{-1}C_\B(\lambda/T)\int h\quad(0\le h\le T).
\]
To see this, purify $h/T$ to an indicator on the incidence atoms of any finite collection of activating regions, using nonatomicity; then exhaust the open superlevel set by finite unions. Continuous functions are differentiated by diameter shrinkage. The usual oscillation estimate, the two maximal bounds, and Chebyshev's inequality show that the measure of the set where the differentiation oscillation exceeds any positive threshold is zero. This proves the assertion, without a doubling hypothesis on $\Psi$.
\end{proof}

For power gauges, restricted weak $(p,p)$ is the condition $C_\B(\alpha)\lesssim\alpha^{-p}$. Full weak $(p,p)$ means $|\{M_\B f>\lambda\}|\lesssim\lambda^{-p}\|f\|_p^p$. Restricted weak type implies weak $L^p$ control on $L^{p,1}$ by layer cake and the equivalent weak norm $\sup_{0<|A|<\infty}|A|^{-1+1/p}\int_A |g|$ for $p>1$. Approximation in $L^{p,1}$ then proves differentiation of that class. Full weak $(p,p)$, similarly, implies differentiation of $L^p$. The converse needed here follows from the flooding argument in Section~\ref{sec:prolif}.

\section{Mixed-exponent dimensional lifting}
\begin{definition}
A native gauge $\Phi$ is doubling if $\Phi(2t)\le D\Phi(t)$ for $t>0$. It has lower power type $p_0>1$ above one if $\Phi(vt)\ge c v^{p_0}\Phi(t)$ for $v,t\ge1$, with $c>0$.
\end{definition}
For bases $\B$ on $\R^n$ and $\C$ on $\R^m$, let $\B\otimes\C$ consist of all independent products $R\times S$. It is again homothecy-invariant and BF. Let $M_x,M_y$ denote the maximal operators in the two variable groups.

\begin{theorem}[Mixed-exponent lifting]\label{thm:product}
Suppose $\Phi=\Phi_\B$ is doubling with lower power type $p_0>1$ above one, and $C_\C(\alpha)\lesssim\alpha^{-q}$ for $1\le q<p_0$. Then
\[
 \Phi_{\B\otimes\C}(t)\asymp\Phi(t)\quad(t\ge0).
\]
If $f$ is a native nonnegative counterexample for $\B$, then $F(x,y)=f(x)\ind_{(0,1)^m}(y)$ is a native counterexample for $\B\otimes\C$. In fact every upper and lower limit of signed averages along a witnessing sequence in $\B$ is realized along a product witnessing sequence at every interior transverse point.
\end{theorem}
\begin{proof}
Product averages give $M_{\B\otimes\C}\le M_xM_y$. For a testing set $E$ let $h=M_y\ind_E$. Then $0\le h\le1$ and by Fubini $|\{h>u\}|\lesssim u^{-q}|E|$. Write $h_j=h\ind_{\{2^{-j-1}<h\le2^{-j}\}}$, $j\ge0$. Choose $0<\gamma<1-q/p_0$ and $b=1-2^{-\gamma}$. With $\lambda_j=b\alpha2^{-\gamma j}$, the sum of the thresholds is $\alpha$. Sublinearity, positivity and monotone convergence imply
\[
 \{M_xh>\alpha\}\subset\bigcup_{j\ge0}\{M_xh_j>\lambda_j\}.
\]
Put $t_j=b^{-1}\alpha^{-1}2^{-(1-\gamma)j}$. When $t_j>1$, the measure of the $j$th event is bounded by $C2^{q(j+1)}|E|\Phi(t_j)$. Other terms vanish. Lower power type and doubling give $\Phi(t_j)\lesssim\Phi(1/\alpha)2^{-p_0(1-\gamma)j}$. Summation converges uniformly since $p_0(1-\gamma)>q$. For the lower estimate use $E_0\times(0,1)^m$ and small transverse regions contained in the unit cube. This gives $C_{\B\otimes\C}(\alpha)\ge C_\B(\alpha)$.

The modular of $F$ is finite by the upper comparison. For a witnessing sequence $R_j\ni x$ of shrinking regions, take $S_j\ni y$ contained in the transverse cube, with diameters tending to zero; these exist by translation and dilation invariance. The average of $F$ over $R_j\times S_j$ equals the average of $f$ over $R_j$, and $F(x,y)=f(x)$. This proves transfer of failure. The same argument works with signed witnesses.
\end{proof}

\begin{corollary}[Power products]\label{cor:power}
If $\Phi_\B(t)\asymp t^p$ for $t\ge1$, $p>1$, and $\B$ fails to differentiate $L^p$, then its product with any finite list of bases having restricted exponents strictly below $p$ is again a counterexample with halo comparable to $t^p$. The transverse factors may be cubes, balls, axis-parallel rectangles, or other counterexample bases with smaller critical exponents.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:product} iteratively. The usual strong maximal indicator bound for rectangles is $\lesssim t(1+\log t)^{m-1}$ \cite{jmz}, hence is bounded by $C_q t^q$ for every $q>1$. On the full Euclidean space the native modular of a general $L^p$ witness additionally requires integrability at small amplitudes; a compactly supported witness is furnished by Corollary~\ref{cor:powerprolif} below.
\end{proof}

The strict separation cannot simply be removed. At equal exponents the following upper bound identifies the loss.
\begin{proposition}[Critical tensor bound]\label{prop:critical}
If both factors satisfy restricted weak $(p,p)$, $p>1$, then
\[
 C_{\B\otimes\C}(\alpha)\lesssim\alpha^{-p}(1+\log(1/\alpha))^p.
\]
\end{proposition}
\begin{proof}
With $h=M_y\ind_E$ as before, write $h=h\ind_{\{h>\alpha/2\}}+h\ind_{\{h\le\alpha/2\}}$. The maximal function of the second term is at most $\alpha/2$. The layer-cake characterization of $L^{p,1}$ and the distribution bound on $h$ give
\[
 \|h\ind_{\{h>\alpha/2\}}\|_{p,1}
 \lesssim |E|^{1/p}(1+\log(1/\alpha)).
\]
The restricted-to-Lorentz estimate for $M_x$ yields the result. Its fiberwise version follows from the same layer-cake argument applied to indicators on the product space using Fubini.
\end{proof}
This is only an upper bound. A power witness need not lie in the larger logarithmic native class, so the proposition alone gives no equal-exponent counterexample.

\section{Anchored inner reconstruction}
Nested exhaustion is often topologically impossible; an annulus, for example, cannot be exhausted by increasing simply connected planar domains. For transferring maximal averages, nestedness can be dispensed with.

\begin{lemma}[Anchored approximation]\label{lem:anchor}
For every bounded nonempty open $U\subset\R^n$, there exists a countable family of finite unions of balls with pairwise disjoint closures, compactly contained in $U$, such that each $x\in U$ belongs to a sequence $V_j$ from this family with $|U\setminus V_j|\to0$ and $\diam V_j\to\diam U$. If $U$ is connected and $n\ge2$, the family may instead consist of domains with real-analytic boundary whose closures are diffeomorphic to closed balls as compact manifolds with boundary.
\end{lemma}
\begin{proof}
For each rational ball $Q$ with $\overline Q\subset U$, and each $j\ge1$, retain $Q$ and choose finitely many additional balls of pairwise disjoint closures in $U\setminus\overline Q$ whose union misses less than $1/j$ of that open set. This is the Vitali covering theorem, with a slight shrinking of a finite selection if necessary. The boundary of $Q$ is null. The resulting sets give the first assertion. Diameter convergence follows since every pair of small balls centered at two prescribed points of $U$ must meet any sufficiently accurate volume approximation.

For the connected case, start with the finite collection of closed balls just chosen. Connect them by an embedded tree of thin tubes inside $U$. Here is a construction of the tree: connect the current joined collection to one unjoined ball by a simple smooth arc avoiding the remaining balls and the already joined collection except at its initial endpoint. Such an arc is obtained by taking a path in $U$ and retaining the segment between its last departure from the joined collection and its first encounter with an unjoined ball, followed by smoothing and transverse endpoint adjustment. A sufficiently thin tube meets only its two endpoint pieces. Smooth the attachments in small collars, keeping the original balls in the interior (first enlarge them slightly inside $U$). The union is a smooth ball: attaching a tube between two distinct ball components is the boundary connected sum of two balls, which is a ball. Iterate finitely many times. The resulting compact smooth ball lies inside $U$ and contains the prescribed finite balls. No cycles are added.

For completeness, take a smooth defining function with nonzero gradient in a tubular neighborhood of its boundary, negative on the inside and positive on the outside, on a large compact box. Approximate it in $C^1$ on that box by a real-analytic function (for example Gaussian convolution after smooth extension). Outside a small tubular neighborhood the signs persist; within the neighborhood the derivative in the normal direction remains strictly positive. The new zero set is a regular analytic hypersurface and a normal graph over the old boundary. Its enclosed domain is diffeomorphic to the smooth ball, still contains the finite target balls, and is compactly contained in $U$. Repeat for each $Q,j$. This proves the claim.
\end{proof}

\begin{theorem}[Reconstruction with uniform distortion]\label{thm:inner}
For every basis $\B$ and $0<\eta<1$, there is a countably generated basis $\V_\eta$ whose prototypes have the geometry in Lemma~\ref{lem:anchor}, satisfying for nonnegative locally integrable $f$
\begin{align}
 M_\B f&\le M_{\V_\eta}f\le\eta^{-1}M_\B f,\label{eq:max}\\
 M_{\B,\delta}f&\le M_{\V_\eta,\delta}f\le\eta^{-1}M_{\B,\delta/\eta}f.\label{eq:trunc}
\end{align}
If $\B$ is a density basis, then so is $\V_\eta$. If its halo is doubling, then $\Phi_{\V_\eta}\asymp\Phi_\B$, and native failure transfers. For signed witnesses, all limits along shrinking witnessing sequences in $\B$ are also realized in $\V_\eta$.
\end{theorem}
\begin{proof}
Reduce to countably many prototypes by Lemma~\ref{lem:count}. For each $U$, take the approximants in Lemma~\ref{lem:anchor} satisfying $|V|\ge\eta|U|$ and $\diam V\ge\eta\diam U$, and include all their homothety copies. The upper inequalities follow from containment, volume and diameter comparison. For a fixed $x\in U$, the anchored approximants eventually satisfy both constraints, and their averages converge to that over $U$ by absolute continuity of integration. They have diameter at most $\diam U$. Taking suprema proves the lower inequalities. For signed witnesses, choose an approximant at each witnessing region with average error less than $1/j$; diameters still shrink. The halo comparison is
\begin{equation}\label{eq:halosand}
 C_\B(\alpha)\le C_{\V_\eta}(\alpha)\le C_\B(\eta\alpha).
\end{equation}
Finiteness and doubling give the remaining claims, including preservation of the modular of the witness.
\end{proof}

\begin{corollary}[Monotone halo reconstruction]\label{cor:monotone}
Choose one fixed countable collection of anchored approximants, and let $\eta_j\uparrow1$, $0<\eta_1<1$. The resulting $\V_{\eta_j}$ are decreasing as families, and
\[
 M_{\V_{\eta_j}}f\downarrow M_\B f,\qquad
 C_{\V_{\eta_j}}(\alpha)\downarrow C_\B(\alpha)
\]
for every nonnegative locally integrable $f$ and $0<\alpha<1$ when $\B$ is a density basis. Every stage retains native failure if the seed halo is doubling.
\end{corollary}
\begin{proof}
The nestedness is now at the level of families rather than individual domains. Squeeze the operators by \eqref{eq:max}, and the halo by \eqref{eq:halosand} and continuity on $(0,1)$ \cite{beznosova}. All distortion constants are bounded by $\eta_1^{-1}$, independently of the refinement depth.
\end{proof}

\section{Topological variants and exact null modifications}
The transfer principle is not confined to topological balls. We record several constructions in which topology and endpoint behavior can be varied independently.

\begin{proposition}[Cavities and small perforations]\label{prop:holes}
Let $\B$ be generated by real-analytic ball domains in dimension $n\ge2$, with doubling halo. For any positive integer $N$ it admits a reconstruction satisfying \eqref{eq:max}--\eqref{eq:trunc} whose prototypes are connected analytic domains with exactly $N$ interior ball cavities. One may also allow the number of cavities to increase without bound along the list of prototypes. In dimension two these domains have first Betti number $N$ for the fixed-$N$ construction.
\end{proposition}
\begin{proof}
For each rational anchor ball compactly contained in a prototype $U$, remove $N$ disjoint closed balls from an open ball inside $U$ disjoint from the anchor. If necessary choose a smaller anchor ball; the rational anchor subcollection with nonempty open complement still covers $U$. Choose their total volume tending to zero. The remaining domain is connected, its boundary consists of the old analytic boundary and the new spheres, and its diameter equals $\diam U$ since the boundary is unchanged near the outer boundary and the diameter of a bounded domain is attained on its closure boundary. This gives anchored approximations and the proof of Theorem~\ref{thm:inner} applies. Choosing $N=j$ at approximation stage $j$ yields the unbounded version.
\end{proof}

\begin{theorem}[Exact null-perforation invariance]\label{thm:null}
For each prototype $U$ of a countably generated basis, take two disjoint compact null sets $K_1,K_2\subset U$. Replace $U$ by $U\setminus K_1$ and $U\setminus K_2$ and take complete orbits. The new basis has exactly the same maximal operators, strict truncations, native halo and differentiated classes as the original basis.
\end{theorem}
\begin{proof}
The two new regions cover $U$. Each has the same volume, integral of every locally integrable function, and diameter as $U$ (it is dense in $U$). Every original anchor is retained by at least one copy; each new anchor was an original anchor. Hence both upper and lower extrema of signed averages coincide, with or without truncation. Equality of the native halos and differentiation classes follows.
\end{proof}
The compact null sets may be scaled copies of generalized Cantor sets; arbitrary changes in such null sets do not affect the maximal function. Positive-volume compact nowhere dense perforations of vanishing volume can instead be used in the anchored approximation argument. This produces fat-Cantor variants, but only with the distortion bound of Theorem~\ref{thm:inner}. These are topological variants, not independent analytic mechanisms for failure.

\begin{proposition}[Affine covariance and finite saturation]
For every invertible linear map $T$, the transformed basis $T\B$ satisfies $M_{T\B}f(Tx)=M_\B(f\circ T)(x)$ and $C_{T\B}=C_\B$. Native certification and failure are preserved. If $T_1,\dots,T_N$ are invertible, the union of the $T_i\B$ has halo between $\Phi_\B$ and $N\Phi_\B$ above one and retains a native counterexample whenever $\B$ has one.
\end{proposition}
\begin{proof}
Change variables in each average and in the distribution measure; diameter shrinkage is equivalent under $T$ and $T^{-1}$. A finite union has maximal operator equal to the maximum of the corresponding operators. The union bound gives its upper halo; inclusion gives the lower halo. The original transformed failure witness has finite modular for the union. No infinite saturation assertion follows.
\end{proof}

\section{Hereditary counterexample proliferation}\label{sec:prolif}
The next results require neither special geometry nor any information about the original counterexample's internal construction. Write $Q=(0,1)^n$ and $D=(-1,2)^n$. A finite prototype block is a finite list of homothecy orbits, not a finite set of individual averaging regions.

\begin{lemma}[Finite deletion]\label{lem:delete}
A finite union of prototype orbits is of weak type $(1,1)$. Consequently, unboundedness of the ratios in \eqref{eq:mod} at a fixed threshold survives deletion of any finite collection of orbits whenever $\Psi(t)\ge t$.
\end{lemma}
\begin{proof}
For each prototype $R$, take a cube $S\supset R$. Its orbit maximal operator is bounded by $(|S|/|R|)M_{\rm cube}$. For finitely many prototypes the maximum of these ratios is finite. The Hardy--Littlewood weak estimate applies. For the deleted orbits the ratio in \eqref{eq:mod} is at most a constant times $\lambda^{-1}\int h/\int\Psi(h)\le C/\lambda$. The original halo is contained in the union of the deleted and retained halos. Thus unboundedness must persist in the retained family.
\end{proof}

\begin{lemma}[Small-cost flooding]\label{lem:flood}
Suppose the ratios in \eqref{eq:mod} are unbounded at $\lambda>0$. Given $\delta,\eps,\zeta>0$, $\zeta<1$, there is a bounded nonnegative $v$ supported in $\overline D$ and a finite prototype block $\F$ from the basis such that
\[
 \int\Psi(v)<\eps,\qquad
 |\{x\in Q:M_{\F,\delta}v(x)>\lambda\}|>1-\zeta.
\]
Here $M_{\F,\delta}$ uses the complete orbits in the block.
\end{lemma}
\begin{proof}
Choose a bounded compact witness and a finite union of activating regions whose cost-to-volume ratio is as small as desired. Restrict the witness to this union; the activating averages are unchanged. Translate and rescale the finite configuration into the unit cube and extend periodically. Let $h>0$ be the union volume in one period and $c$ the witness cost there. On the unit torus, $L=\lceil h^{-1}\log(2/\zeta)\rceil$ independent uniform translates have expected uncovered fraction at most $(1-h)^L\le\zeta/2$. Thus some deterministic list covers more than $1-\zeta$. The maximum of the translated witnesses has cost at most $Lc\le(1+\log(2/\zeta))c/h$. Rescale to period $1/N$ for a large integer $N$, and restrict to $D$. All periodic activating regions meeting $Q$ are contained in $D$ and have diameter less than $\delta$ for sufficiently large $N$. The cost is at most $3^n Lc$. The initial ratio can make this less than $\eps$. All activating regions used belong to the finitely many original orbits. The probabilistic averaging here only selects a finite collection of translates of an already existing witness; it does not construct a seed basis.
\end{proof}

\begin{theorem}[Universal hereditary failure]\label{thm:universal}
Let $\B$ be any native counterexample. There exist pairwise disjoint nonempty finite prototype blocks $\F_j\subset\B$ and a single nonnegative compactly supported function $f$ with $\int\Phi_\B(f)<\infty$ such that, for every infinite $A\subset\mathbb N$,
\[
 \B_A=\bigcup_{j\in A}\F_j
\]
is a native counterexample. There is a common positive-measure set on which every $\B_A$ fails to differentiate $f$; the set is independent of $A$.
\end{theorem}
\begin{proof}
Reduce to countable prototypes by Lemma~\ref{lem:count}; by Lemma~\ref{lem:failure} the ratios in \eqref{eq:mod} with $\Psi=\Phi_\B$ are unbounded at some fixed $\lambda>0$. Choose $0<\eps<\lambda/2$. At step $j$, delete all earlier blocks; Lemma~\ref{lem:delete} preserves unboundedness. Apply Lemma~\ref{lem:flood} to find $v_j$ and a new block $\F_j$ with cost less than $\eps 2^{-j}$ and an exceptional set in $Q$ of measure less than $2^{-j}$ at cutoff $2^{-j}$ and threshold $\lambda$. Define $f=\sup_j v_j$. The estimate $\Phi_\B(\sup_j v_j)\le\sum_j\Phi_\B(v_j)$ holds whenever the supremum is attained, and also when it is positive and not attained, since then infinitely many positive terms exceed a fixed positive value. Extend the gauge at infinity by $+\infty$. Thus $\int\Phi_\B(f)\le\eps$ and $f$ is finite a.e. Borel--Cantelli yields a common full-measure subset of $Q$ on which all but finitely many stages activate $f$.

For any infinite $A$, shrinking regions in those stages yield upper limit at least $\lambda$. Since $\int f\le\eps$, the set $\{x\in Q:f(x)\ge\lambda/2\}$ has measure at most $2\eps/\lambda<1$. Removing it gives the same positive-measure failure set for all $A$. Each $\B_A$ is a nonempty invariant BF family with $C_{\B_A}\le C_\B$, hence is a density basis. Its native gauge is dominated by $\Phi_\B$, so the common witness has finite native modular for every $A$.
\end{proof}

\begin{corollary}[Power-endpoint proliferation]\label{cor:powerprolif}
Suppose $C_\B(\alpha)\lesssim\alpha^{-p}$ for $p>1$, but $M_\B$ fails full weak $(p,p)$. Then the blocks may be chosen so that a single compactly supported $f\in L^p$ has
\[
 \lim_{\delta\downarrow0}M_{\B_A,\delta}f(x)=\infty
\]
for a.e. $x\in Q$, simultaneously for every infinite $A$. Every $\B_A$ satisfies restricted weak $(p,p)$ and is a native counterexample.
\end{corollary}
\begin{proof}
Use $\Psi(t)=t^p$ in Lemmas~\ref{lem:delete} and \ref{lem:flood}, with the following change in the finite-deletion proof: finite orbits are strong $L^p$, hence their weak $(p,p)$ ratios are bounded. Failure of full weak type gives unbounded ratios for $t^p$ at every threshold by homogeneity and monotone truncation. At stage $j$ flood at threshold $j$ with $L^p$ cost less than $2^{-j}$. The supremum of the witnesses has finite $L^p$ norm and compact support. The same Borel--Cantelli argument gives the claimed infinite upper limit. Compact support handles the linear part of the native gauge.
\end{proof}

\begin{corollary}[Continuum many almost-disjoint counterexamples]\label{cor:continuum}
Under the hypothesis of Theorem~\ref{thm:universal}, there are $2^{\aleph_0}$ distinct native counterexample subbases with pairwise intersections consisting of at most finitely many prototype orbits, all sharing the same failure witness. Under the power hypothesis of Corollary~\ref{cor:powerprolif}, the common witness has infinite upper limit almost everywhere on $Q$.
\end{corollary}
\begin{proof}
Enumerate finite binary strings by the positive integers. Each infinite binary sequence determines an infinite set of indices of its prefixes. Distinct infinite sequences share only finitely many prefixes. Apply the preceding results to this almost-disjoint family of index sets. Disjointness of the finite blocks gives the asserted intersection property. Partitioning the integers into countably many infinite sets also produces countably many completely disjoint orbit subbases.
\end{proof}

\begin{proposition}[Retention of the critical exponent]\label{prop:exponent}
Under Corollary~\ref{cor:powerprolif}, for every infinite $A$,
\[
 \limsup_{t\to\infty}\frac{\log\Phi_{\B_A}(t)}{\log t}=p.
\]
If the seed has $\Phi_\B(t)\asymp t^p$ for $t\ge1$, the blocks can additionally be selected so that for every infinite $A$,
\[
 \limsup_{t\to\infty} t^{-p}\Phi_{\B_A}(t)>0.
\]
\end{proposition}
\begin{proof}
The upper inequality follows by inclusion. A smaller limsup would give restricted weak $(q,q)$ for some $1<q<p$, and interpolation with $L^\infty$ (or the restricted-to-Lorentz estimate followed by interpolation) would yield strong $L^p$ boundedness, contradicting the divergence. For the second assertion, at stage $j$ after selecting the flooding block, the remaining basis differs from the seed by only finitely many orbits. Their halo is at most $K_j t$. The retained halo is therefore at least $c t^p-K_j t$, where $c>0$ is independent of $j$. Select $t_j>j$ sufficiently large to make this at least $ct_j^p/2$. A finite union of regions witnesses at least $ct_j^p/4$ in the normalized indicator halo, by the definition of the supremum and exhaustion by finite unions. Add those orbits to the current block. Every infinite subbasis then retains the lower bound along its selected subsequence of $t_j$.
\end{proof}
This is an orbit-level proliferation result, not a claim of pairwise inequivalent maximal operators. Nor does the limsup assertion give a two-sided $t^p$ estimate at every scale.

\section{A deterministic critical incidence model}\label{sec:model}
We now construct an alternative finite obstruction independently of the existence of a seed. Let $p>1$ and $r=p/(p-1)$. For a finite collection $\F=\{R_i\}$ of positive-measure sets, let $U=\bigcup_i R_i$, $d\mu=|U|^{-1}\ind_U dx$, and write
\[
 g_i=\frac{|U|}{|R_i|}\ind_{R_i},\qquad
 g_\pi=\sum_i\pi_i g_i,\quad \pi\in\Delta_N,
\]
where $\Delta_N$ is the probability simplex. A restricted certificate for a subcollection is a mixture having uniformly bounded weak $L^r(\mu)$ norm. Indeed, if every region of that subcollection is activated by an indicator at threshold $\alpha$, integration of its mixture over the testing set gives
\[
 \alpha<\int_E g_\pi\,d\mu\lesssim_p
 \|g_\pi\|_{r,\infty}\left(\frac{|E\cap U|}{|U|}\right)^{1/p}.
\]
In contrast, the full weak estimate is governed by strong complementary energy. For a fixed finite configuration the minimax identity
\begin{equation}\label{eq:minimax}
 \inf_{\pi\in\Delta_N}\|g_\pi\|_{L^r(\mu)}
 =\sup_{\substack{h\ge0\\\|h\|_{L^p(\mu)}\le1}}
 \min_i\int h g_i\,d\mu
\end{equation}
follows by conditional expectation on the finite incidence partition, finite-dimensional minimax on the positive unit ball and probability simplex, and $L^p$ duality. In particular a full weak $(p,p)$ inequality with constant $K$ in its distribution form implies the left side of \eqref{eq:minimax} is at most $K^{1/p}$: if all averages exceed $a$, then $|U|\le K a^{-p}\int_U h^p$, and one lets $a$ approach the minimum average. Conversely, a uniform bound on the left side for every finite subcollection implies full weak type by H\"older's inequality and exhaustion of the halo by finite unions. This is the power case of the complementary-energy criterion in \cite{companion}.

\subsection{Construction}
For an integer $J\ge1$, divide a finite probability space into bands $B_0,\ldots,B_J$ with probabilities
\[
 b_j=c_J2^{-rj},\qquad c_J=\left(\sum_{j=0}^J2^{-rj}\right)^{-1}.
\]
Let $m_0=2^{-J-1}$, $N=m_0^{-1}$ and $\theta_j=m_0 2^j\le1/2$. The atoms of band $B_j$ are the vectors $\omega\in\{0,1\}^N$, of weights
\[
 b_j\theta_j^{|\omega|}(1-\theta_j)^{N-|\omega|}.
\]
These are specified deterministic weights; probability notation is merely a convenient way of summing them. Define
\[
 R_i=\{(j,\omega):\omega_i=1\},\quad 1\le i\le N,
 \qquad S_J=\sum_{j=0}^J b_j2^j.
\]
All regions have measure $m=m_0 S_J$. Since $r>1$, $1\le S_J\lesssim_p1$. Crucially, each region has the same normalized mass in band $j$:
\begin{equation}\label{eq:band}
 \frac{|R_i\cap B_j|}{|R_i|}=\frac{b_j2^j}{S_J}.
\end{equation}
We realize this weighted finite space as a nonatomic probability space by replacing each atom by an interval of its exact weight. The averaging regions are unions of those intervals; we use open intervals and ignore their finitely many endpoints. Thus the construction can be read either as a weighted incidence model or as an actual finite open-region configuration in $(0,1)$. The bounds below apply to arbitrary measurable testing sets, not just unions of whole atoms.

\begin{theorem}[Deterministic finite separation]\label{thm:model}
Let $\F_J=\{R_1,\ldots,R_N\}$ be the above finite family, without adding translations or dilations. Uniformly in $J$,
\begin{equation}\label{eq:restr}
 |\{M_{\F_J}\ind_E>\alpha\}|\lesssim_p\alpha^{-p}|E|\quad(0<\alpha<1).
\end{equation}
For its full collection,
\begin{equation}\label{eq:energy}
 \inf_{\pi\in\Delta_N}\int_U g_\pi^r\,d\mu\gtrsim_p J+1.
\end{equation}
There are explicit nonnegative functions $f_J$ with $\int f_J^p\asymp_p(J+1)^{1-p}$ whose averages on every region equal $2$, while $|U|\ge1-e^{-1}$. In particular the full weak $(p,p)$ constants diverge at least as $(J+1)^{p-1}$.
\end{theorem}
\begin{proof}
Take any nonempty subcollection indexed by $I$, of size $k$. Put $U_I=\bigcup_{i\in I}R_i$, $u=|U_I|$, and $a=km/u\ge1$. The uniform mixture for this subcollection is
\[
 g_I=\frac{u}{km}\sum_{i\in I}\ind_{R_i}.
\]
On band $B_j$ the multiplicity $X_j$ has binomial distribution with parameters $k,\theta_j$, and $g_I=X_j/a$. Fix an integer $\ell>r$. For $H\ge2\ell$, the falling factorial moment gives
\[
 \Pr(X_j>aH\mid B_j)
 \le\min\left\{1,\frac{(k\theta_j)^\ell}{(aH/2)^\ell}\right\}
 \le\min\{1,(2u2^j/H)^\ell\},
\]
using $k\theta_j=au2^j/S_J$. This remains true for $k<\ell$, when the relevant event is empty. Summing over the bands and splitting at $2^j\asymp H/u$ yields
\begin{align*}
 |\{g_I>H\}|&\lesssim_p\sum_{j=0}^J2^{-rj}
             \min\{1,(2u2^j/H)^\ell\}\\
 &\lesssim_p (u/H)^r.
\end{align*}
With $\mu_I=u^{-1}\ind_{U_I}dx$, the normalized distribution is thus at most $C_p u^{r-1}H^{-r}\le C_p H^{-r}$. The range $H<2\ell$ is trivial. Therefore $\|g_I\|_{L^{r,\infty}(\mu_I)}\lesssim_p1$, uniformly over every subcollection and $J$. The restricted certificate estimate preceding \eqref{eq:minimax} proves \eqref{eq:restr} by taking the subcollection of all activated regions.

For the full collection, $N\theta_j\ge1$, so $u=|U|=\sum_j b_j[1-(1-\theta_j)^N]\ge1-e^{-1}$. Identity \eqref{eq:band} holds for every mixture. Jensen's inequality on $B_j\cap U$ gives
\begin{align*}
 \int_{B_j\cap U}g_\pi^r\,d\mu
 &\ge\frac{(b_j2^j/S_J)^r}{\mu(B_j\cap U)^{r-1}}\\
 &\ge u^{r-1}S_J^{-r} b_j2^{rj}\gtrsim_p1.
\end{align*}
Summing gives \eqref{eq:energy}.

Finally set
\[
 F_J=\sum_{j=0}^J2^{(r-1)j}\ind_{B_j},\qquad
 f_J=\frac{2S_J}{c_J(J+1)}F_J.
\]
Since $p(r-1)=r$, we have $\int F_J^p=c_J(J+1)$. By \eqref{eq:band}, every average of $F_J$ is $c_J(J+1)/S_J$, so every average of $f_J$ is exactly $2$. Its $p$th power integral has the claimed size, while its halo at threshold one contains $U$. This completes the proof.
\end{proof}

\begin{proposition}[Sharp finite-scale power profile]\label{prop:profile}
For the same finite model there are thresholds $t_j\asymp_p 2^{(r-1)j}$, $0\le j\le J$, with $t_j>1$, at which the indicator halo satisfies $\Phi_{\F_J}(t_j)\asymp_p t_j^p$. Here the notation means the finite-family Tauberian constant at $1/t_j$, not the native halo of an invariant basis.
\end{proposition}
\begin{proof}
Choose $E=B_j$ and $t_j=2S_J/(b_j2^j)$. By \eqref{eq:band}, every region is activated at $1/t_j$, so the ratio is at least $u/b_j\gtrsim_p2^{rj}$. Since $p(r-1)=r$ and $S_J,c_J$ are bounded above and below, this is $\gtrsim_p t_j^p$. The upper bound is \eqref{eq:restr}. The test sets may contain atoms outside $U$, which only enlarges their denominator; the lower bound remains valid.
\end{proof}

The balance $b_j(2^j)^r\asymp1$ explains the phenomenon: each level contributes a fixed amount to strong complementary energy, while the weak certificate stays bounded. The explicit witness realizes the same accumulation directly, rather than relying on the duality argument alone.

\section{From finite obstruction to invariant geometry}\label{sec:orbit}
The finite model solves an incidence problem, not the orbit problem. For a family of prototypes $\F$, write
\[
 \orb(\F)=\{a+sR:R\in\F,\ a\in\R^n,\ s>0\}.
\]
The missing step is to realize a sequence of finite obstructions with a uniform restricted estimate after taking all such orbits. Arbitrary relative translations and scales can destroy the prescribed incidence distribution.

\begin{proposition}[Sufficient orbit-realization criterion]\label{prop:orbit}
Suppose there exist finite Euclidean open-region configurations $\mathcal G_J$ and bounded compactly supported $w_J\ge0$ with
\[
 \int w_J^p\to0,\qquad |\{M_{\mathcal G_J}w_J>1\}|\ge c>0.
\]
Assume that for every finite collection $\mathcal H$ from $\bigcup_J\orb(\mathcal G_J)$ there is a probability mixture of its normalized indicators with weak $L^r$ norm at most $K$, relative to normalized measure on its union, where $K$ is independent of $\mathcal H$. Then $\B=\bigcup_J\orb(\mathcal G_J)$ is a native counterexample satisfying $C_\B(\alpha)\lesssim_p K^p\alpha^{-p}$. If it also retains the lower profiles of Proposition~\ref{prop:profile} for arbitrarily large $J$ with uniform constants, its native halo is comparable to $t^p$ above one.
\end{proposition}
\begin{proof}
Apply the restricted certificate to a finite union of activating regions and exhaust the halo by finite unions. This proves the restricted estimate and density admissibility. The functions $w_J$ violate full weak type; Corollary~\ref{cor:powerprolif} (or its flooding construction applied to $\B$) supplies a compactly supported native divergence witness. The profile thresholds in Proposition~\ref{prop:profile} have uniformly bounded consecutive ratios, with first threshold uniformly bounded and largest threshold tending to infinity. Monotonicity fills the intervening scales, while $\Phi_\B(t)\ge t$ covers the bounded initial interval. This proves the final claim.
\end{proof}

The criterion is sufficient, not an assertion that the interval realization in Section~\ref{sec:model} satisfies its hypothesis. Checking only the configurations $\mathcal G_J$ is insufficient; even checking each separately saturated level would not control mixed-level finite collections. For countably many prototypes rational homotheties suffice for maximal testing by Lemma~\ref{lem:count}, but countability does not furnish a uniform estimate.

There is also a simple restriction on possible realizations. If every prototype $R$ is contained in an axis-parallel cube $Q_R$ with $|Q_R|/|R|\le K_0$ uniformly, then the basis maximal operator is dominated by $K_0M_{\rm cube}$ and has weak type $(1,1)$. Hence any power-endpoint construction must escape uniform cube filling. This obstruction is preserved under any fixed invertible affine change of coordinates. A geometric regularization that secretly imposes uniform filling cannot preserve the critical failure.

\subsection{Directions for independent realization}
We distinguish several prospective constructions and their obligations. A generalized Cantor placement would encode the band measures and incidences at each refinement scale, but must also control cross-scale affine correlations. A deterministic block-design or arithmetic-grid placement could enforce exact incidence frequencies for aligned copies, but must bound all off-grid resonances. Equal-critical-exponent products, by Proposition~\ref{prop:critical}, raise a separate native logarithmic endpoint question. Finally a non-doubling native halo would give a different obstruction altogether: for any $0<\lambda<1$, failure of doubling implies $\sup_t\Phi_\B(t/\lambda)/\Phi_\B(t)=\infty$ by iteration. Testing $t\ind_E$ at threshold $\lambda$ and applying Lemma~\ref{lem:flood} at successive scales then produces a native failure witness of arbitrarily small modular. This last argument assumes that such a density basis exists; it does not construct one.

These directions have a common goal but not a common proof. The deterministic finite model gives an explicit target for geometric realization, and the transfer theorems can be applied after a seed is verified. They do not eliminate the missing uniformity requirement.

\section{Consequences and scope}
\begin{corollary}[Conditional geometric proliferation in every dimension]\label{cor:goel}
Assume the stated power-halo conclusions of Goel's preprint \cite{goel} for a fixed $p>1$. Then for every $n\ge1$ there exist native counterexamples with halo comparable to $t^p$ and finite disjoint ball-union prototypes. For $n\ge2$ there exist native counterexamples with real-analytic ball prototypes, with any prescribed finite number of interior cavities, and with Cantor-perforated prototypes. In each dimension there are continuum many pairwise almost-disjoint counterexample orbit subfamilies with a common $L^p$ divergence witness and critical exponent $p$ in the limsup sense of Proposition~\ref{prop:exponent}.
\end{corollary}
\begin{proof}
Use the claimed one-dimensional seed for unrestricted lifting, and the claimed connected planar seed for the analytic-ball conclusion. Theorem~\ref{thm:product} with cube factors gives the higher-dimensional products. Apply Theorem~\ref{thm:inner}, Proposition~\ref{prop:holes} and Theorem~\ref{thm:null} as appropriate. The proliferation assertions follow from Corollary~\ref{cor:powerprolif} and Proposition~\ref{prop:exponent}. Finite deletion and extraction can be performed after regularization, so the extracted prototypes retain the imposed geometry. No claim is made that every extracted subbasis retains the exact power profile at all scales.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Counterexample mechanisms and the scope of their conclusions.}\label{tab:scope}
\begin{tabular}{@{}p{.27\linewidth}p{.39\linewidth}p{.26\linewidth}@{}}
\toprule
Mechanism & Guaranteed conclusion & Required hypothesis\\
\midrule
Subcritical products & Native halo equivalence; transfer of witnesses & Doubling, lower power type, exponent gap\\
Anchored inner approximation & Finite ball unions; analytic balls for connected seeds & Doubling for native transfer\\
Cavities and fractals & Prescribed finite topology; exact null invariance & Appropriate seed geometry\\
Affine maps and finite unions & Native transfer under fixed or finite transformations & Existing seed\\
Almost-disjoint extraction & Continuum many native counterexamples; common witness & Any native counterexample\\
Deterministic layered model & Uniform restricted estimates; divergent full constants & None beyond $p>1$; finite family only\\
Full orbit realization & Independent Euclidean seed & Uniform mixed-orbit bound not proved\\
\bottomrule
\end{tabular}
\end{table}

The principal conclusions of this paper are structural. Strict exponent separation allows substantially more general dimensional lifting than ordinary cube products. Anchored approximation separates the transfer of averaging operators from the topological constraints of nested exhaustion. Hereditary proliferation shows that native failure, once present, cannot be isolated in a finite collection of exceptional prototype orbits. In particular, topological regularity by itself cannot rule out the power obstruction, conditional on the relevant seeds.

The independent deterministic construction gives a finite analogue of the required restricted/full weak separation with explicit, scale-sharp tests. Its use of a weighted Boolean product does not amount to a proof of a Euclidean density basis after orbit saturation. The remaining question is whether one can achieve the same band balance and uniform certificate for every mixed translated and dilated configuration. The convex case, equal-critical-exponent native endpoint, and existence of non-doubling native halos are not settled here. No exhaustive priority review or independent validation of the proof in \cite{goel} is claimed.

\section*{Acknowledgments}
The author conceived the research programme. AI tools were used to assist with mathematical deductions and manuscript preparation.



\begin{thebibliography}{99}
\bibitem{berezhnoi} E. I. Berezhnoi and A. V. Novikov, \emph{The halo problem in the theory of differentiation of integrals}, Izv. Math. \textbf{66} (2002), 659--681. \url{https://doi.org/10.1070/IM2002v066n04ABEH000393}.
\bibitem{beznosova} O. Beznosova and P. Hagelstein, \emph{Continuity of halo functions associated to homothecy invariant density bases}, Colloq. Math. \textbf{134} (2014), 235--243. \url{https://doi.org/10.4064/cm134-2-7}.
\bibitem{deguzman} M. de Guzm\'an, \emph{Differentiation of Integrals in $\mathbb R^n$}, Lecture Notes in Mathematics, vol. 481, Springer, 1975.
\bibitem{goel} D. Goel, \emph{De Guzm\'an's (1975) Halo Conjecture Is False}, preprint, first version December 12, 2026, Hexagon:2612.01576v1. \url{https://hexagonmath.org/2612.01576v1}. Claimed disproof, used conditionally here.
\bibitem{hagelstein} P. Hagelstein, \emph{Current perspectives on the Halo Conjecture}, Adv. Nonlinear Stud. \textbf{25} (2025), 489--501. \url{https://doi.org/10.1515/ans-2023-0157}.
\bibitem{jmz} B. Jessen, J. Marcinkiewicz and A. Zygmund, \emph{Note on the differentiability of multiple integrals}, Fund. Math. \textbf{25} (1935), 217--234.
\bibitem{rubio} B. Rubio, \emph{The property of weak type $(p,p)$ for the Hardy--Littlewood maximal operator and derivation of integrals}, Studia Math. \textbf{57} (1976), 251--255.
\bibitem{soria} F. Soria, \emph{Note on differentiation of integrals and the halo conjecture}, Studia Math. \textbf{81} (1985), 29--36. \url{https://doi.org/10.4064/sm-81-1-29-36}.
\bibitem{companion} F. Sun, \emph{Beyond the Halo Conjecture: Structure and Extensions}, preprint, December 13, 2026. \url{https://arxiv.org/abs/2612.20778}.
\end{thebibliography}
\end{document}